\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=1in]{geometry}
\usepackage{tikz}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdfauthor={Yan Ru Pei},pdfsubject={Working paper, v1, December 18, 2026}}
\newcommand{\norm}[1]{\lVert #1\rVert_{\mathrm F}}

\newtheorem{theorem}{Theorem}

\newtheorem*{packing}{Lemma}
\newtheorem*{claim}{Claim}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\openpre}[2]{\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/#1/paper.pdf}{#2}}
\author{Yan Ru Pei\\[2pt]\small Independent researcher, USA}
\date{December 18, 2026\\[3pt]\small Working paper, v1}
\newcommand{\disclosure}{%
  \paragraph*{Author's note.}
  OpenAI Codex developed the arguments and drafted the manuscript at the author's direction.
  Separate Codex reviewers checked the local proofs. This working paper has not undergone
  human peer review. The cited preprint theorems are used as stated, without an
  independent audit of their proofs.}

\hypersetup{pdftitle={Nearly uniform queries and the precision cost of modular retrieval},
  pdfkeywords={modular retrieval, induced matchings, tensor rank, arithmetic tensor geometry}}
\title{\bfseries Nearly uniform queries and the precision cost\\of modular retrieval}

\begin{document}
\maketitle

\begin{abstract}
We consider two questions of Feng on modular retrieval with two factorizations. For $d=2^n$ we construct query distributions with uniform marginals and maximum point mass $(1+o(1))/d^2$ for which $d^{1+o(1)}$ binary products suffice for exact retrieval on the support. The construction uses a regular bipartite graph decomposed into induced matchings. We determine the optimal common width exponent over query distributions with a prescribed upper bound on the point masses. For uniform queries, modulus four and widths $\lfloor d^{6/5}\rfloor$, we reduce the upper bound on the fractional precision exponent from $4/5$ to $\sqrt{2}-6/5$. The bound is sharp under a denominator condition on one summand. We also determine the decay exponent of the improvement over the zero output at sublinear fractional precision. The uniform-query results assume the cited crossing theorems of OpenAI and Feng.
\end{abstract}

\section{Introduction}

In the modular retrieval problem of Feng \cite[\S\S14, 18]{feng}, a query $(i,j)$ specifies a row of a matrix whose columns are indexed by candidate addresses $(k,l)$. The target is the identity matrix on $[d]^2$, where $d=2^n$. We write the target and the uncorrected score as
\[
 Y_{ijkl}=\mathbf 1_{i=k}\mathbf 1_{j=l},\qquad
 X_{ijkl}=\sum_{a=1}^{m} A_{aij}B_{akl}+
           \sum_{c=1}^{v} C_{cil}D_{cjk}.
\]
The two sums, called banks, have widths $m$ and $v$. The factors are real and fixed across queries. Only their combined score $X$ must lie in $2^{-b}\mathbb Z$ entrywise. For integers $b\ge0$ and $q\ge1$, the decoder may return any $U=X+G$ with $G_{ijkl}\in2^q\mathbb Z$. For a probability distribution $\pi$ on the queries, the loss is
\[
 L_\pi(U)=\sum_{ij}\pi_{ij}\sum_{kl}|Y_{ijkl}-U_{ijkl}|^2.
\]
For uniform queries this equals $\norm{Y-U}^2/d^2$. Let $E_n$ be the infimum of its square root in this case. Write $\log m=n\rho+o(n)$ and $\log v=n\tau+o(n)$, with logarithms to base two.

Feng \cite[Theorem 14.3 and Corollary 14.4]{feng}, using \cite{geo,atg}, proves that $E_n\to1$ if $\rho^2+\tau^2<4$ and $\log(1+b/q)=o(n)$. The zero score has relative error one. This raises two questions \cite[p.~133]{feng}. Does the obstruction persist for nonproduct query distributions with $\max\pi_{ij}\le C/d^2$ and bounded $b/q$? Under uniform queries, how much precision suffices to obtain a fixed improvement when $m=v=\lfloor d^{6/5}\rfloor$ and $q=2$?

Theorem~\ref{thm:diffuse} answers the first question negatively for every fixed $C>1$. Its construction and matching width bound are elementary. Theorem~\ref{thm:pack} bounds the infimum in the second question and determines it under an additional denominator hypothesis. The unrestricted infimum remains undetermined. Theorem~\ref{thm:gain} treats uniform queries when $b=o(n)$.

\section{A counterexample with uniform marginals}\label{queries}
\begin{theorem}\label{thm:diffuse}
There are query laws with uniform marginals and $\max\pi_{ij}=(1+o(1))/d^2$ for which $L_\pi=0$ with the first bank unused, $v=d^{1+o(1)}$, binary factors, $b=0$ and $G=0$. There are also strictly positive laws with those marginal and maximum bounds and vanishing loss at the same widths.

More generally prescribe integer bit counts with $1+b/q=d^{\gamma+o(1)}$, $\gamma\ge0$. Among laws with $\max\pi_{ij}\le C/d^2$ for any fixed $C>1$, the minimum common-width exponent at any fixed loss tolerance in $(0,1)$ is $(1-\gamma)_+$. One sequence of query laws works for every such budget, with loss tending to zero.
\end{theorem}

At $C=1$ the only possible law is uniform. The change for $C>1$ depends on the joint law. Feng's Proposition 18.1 rules out such a saving for mixtures of product laws with common bounds on the two marginal densities. The near-complete graph construction below adapts the geometric method of Alon, Moitra and Sudakov \cite{ams}. Strong edge coloring and induced matchings also occur in the coding constructions of \cite{yan,shanmugam}.

\subsection{Induced matchings and exact retrieval}

View a query as an edge of a simple bipartite graph $E$ on two copies of $[d]$. Suppose its edges are partitioned into $V$ induced matchings $M_c$. This means two distinct edges $(x,y),(x',y')$ in the same class share no endpoint, and neither $(x,y')$ nor $(x',y)$ belongs to $E$.

Figure~\ref{fig:matching} illustrates this condition. We use only the second bank, with
\[
C_{cil}=\mathbf 1_{(i,l)\in M_c},\qquad D_{cjk}=\mathbf 1_{(k,j)\in M_c}.
\]
For a query $(i,j)\in E$, the correct address $(k,l)=(i,j)$ contributes once. Any other nonzero score would put $(i,l)$ and $(k,j)$ in a single class as distinct edges. Their cross edge $(i,j)$ would be forbidden. Hence every score in the row is correct. At any query, the pair $(i,l)$ fixes at most one class, making all scores binary. There is no division, rounding or correction.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=1.5cm,y=.8cm]
\draw[thin,densely dotted] (0,0) rectangle (1,1);
\foreach \x/\y in {0/0,1/1}{\fill(\x,\y) circle(2.6pt);}
\foreach \x/\y in {0/1,1/0}{\node[inner sep=0pt] at (\x,\y){$\times$};}
\node[left=5pt] at (0,1){$i$};\node[left=5pt] at (0,0){$k$};
\node[above=5pt] at (0,1){$j$};\node[above=5pt] at (1,1){$l$};
\end{tikzpicture}
\caption{Two edges $(i,l)$ and $(k,j)$ in a common matching class (dots). Their product contributes to the score at query $(i,j)$ and address $(k,l)$. Both crossed queries (crosses) lie outside the support.}
\label{fig:matching}
\end{figure}

In fact the minimum width of a \emph{nonnegative second bank alone} for exact raw scores on $E$ equals the strong chromatic index of $E$, the least number of induced matching classes in an edge partition. Assign each edge to any term positive on its correct address. If distinct edges $(i,l)$ and $(k,j)$ receive the same term, then its factors also give a positive score at query $(i,j)$ and address $(k,l)$, and likewise for the reversed pair. These are incorrect addresses, and nonnegativity precludes cancellation. Neither cross query can be in $E$. This proves the converse in this restricted model.

The periodic construction that follows keeps the two side lengths exactly $2^n$ and makes the graph regular.

\subsection{A regular bipartite construction}

For large $n$ put $a=\lfloor (\log_2 n)/8\rfloor$, $h=2^a$, $r=\lfloor n/a\rfloor$, $s=2^{n-ar}<h$. Give each side the alphabet
$(\mathbb Z/h\mathbb Z)^r\times[s]$.
For labels $(x,u),(y,v)$ use representatives $x,y\in\{0,\ldots,h-1\}^r$. Let $\widehat y$ be the unique integer lift of $y$ with $x-\widehat y\in[-h/2,h/2)^r$, and put
$D(x,y)=\|x-\widehat y\|_2^2$.
This is the minimum squared Euclidean distance over lifts. With $\mu=\mathbb E D(x,y)$ for independent uniform labels, take
\[
E=\{((x,u),(y,v)):\ |D(x,y)-\mu|\le r\}.
\]
The difference vector is uniform on the centered residue cube, so the variance of $D$ is at most $rh^4$. Chebyshev gives $1-|E|/d^2\le h^4/r=o(1)$. Translation invariance of the differences makes all left and right degrees equal. Uniform measure on $E$ consequently has uniform marginals and the asserted cap. In fact its total variation distance to the uniform joint law is exactly $1-|E|/d^2$.

Color the possible $x$ so that two different points at ordinary squared distance at most $2r$ get different colors. There is a greedy coloring $\kappa$ with at most $c^r$ colors for an absolute constant $c$. Indeed the number of potential neighbors including the point itself is bounded by
\[
\#\{z\in\mathbb Z^r:\|z\|^2\le2r\}\le
\left(e^2\sum_{k\in\mathbb Z} e^{-k^2}\right)^r .
\]
Assign every edge the key $(u,v,x+\widehat y,D(x,y),\kappa(x))$. The number of keys satisfies $V\le s^2(3h)^r(rh^2+1)c^r=d^{1+o(1)}$. Here the sum coordinate is an ordinary integer vector, and $r=o(n)$, $\log_2 h=o(n)$.

For distinct edges with the same key let $z=x+\widehat y=x'+\widehat y'$ and let $D$ be their common squared distance. Necessarily $x\ne x'$ since otherwise the sum and suffixes determine the whole edge. Thus $\|x-x'\|^2>2r$. The parallelogram identity gives
\[
\|x-\widehat y'\|^2=\|x'-\widehat y\|^2
=\left\|\frac{(2x-z)+(2x'-z)}2\right\|^2
=D-\|x-x'\|^2<\mu-r .
\]
The actual torus cross distances can only be smaller. Both cross pairs are absent, which also excludes sharing a right endpoint. Every key therefore defines an induced matching. There are at least $|E|/d=d^{1-o(1)}$ nonempty classes because a matching has at most $d$ edges.

\subsection{Packing the matching classes}

Take $t=q+2n$ and $p=\min(V,1+\lfloor b/t\rfloor)$, where $V$ now counts nonempty classes. Divide the classes into buckets of at most $p$, numbering positions within each from 0. In each bucket use the single product
\[
\left(\sum_{a}2^{ta} C_{ail}\right)
\left(\sum_{c}2^{-tc} D_{cjk}\right).
\]
This applies the precision device of \cite[\S15.3]{feng} to \emph{matching colors}. The whole score is on the prescribed grid because $t(p-1)\le b$. For a fixed quadruple at most one term of the expanded sum over all buckets can be nonzero, since each of $(i,l)$ and $(k,j)$ belongs to at most one class. Whenever $a>c$, remove that term by a multiple of $2^q$. Whenever $a<c$, the term has absolute value at most $2^{-t}$. The terms with $a=c$ give exactly the previous score. Every query in $E$ now has squared error at most $d^2 2^{-2t}=o(1)$, and all decoded entries for all queries are between zero and one.

Thus $v=\lceil V/p\rceil=d^{(1-\gamma)_++o(1)}$ if $1+b/q=d^{\gamma+o(1)}$, using $1\le t/q\le 1+2n$. For full support mix the law on $E$ with weight $d^{-3}$ of the uniform law on all queries. The extra loss is at most $d^{-3}d^2=o(1)$, and the cap and uniform marginals persist.

\subsection{A lower bound under a pointwise probability cap}

Let $\max\pi_{ij}\le C/d^2$ and $L_\pi(U)\le1-\eta$, $0<\eta<1$. At least $\eta/2$ of the query mass has squared row error at most $1-\eta/2$ by Markov's inequality. Hence at least $\eta d^2/(2C)$ distinct queries are good.

For every integer $1\le k\le d$ choose $k$ first-field labels that retain $N\ge\eta k d/(2C)$ good pairs, by averaging. Keep exactly the good pairs therein and restrict both the query rows and the candidate columns to that same set. The target is $I_N$, the squared Frobenius error is at most $(1-\eta/2)N$, and both grids survive. The raw rank is at most $m+vk^2$. Indeed the first bank costs $m$ and each second-bank term is a Kronecker product up to permutation on the larger $k\times d$ alphabet pair, with factors of sizes $k\times d$ and $d\times k$. Taking a submatrix cannot increase rank. This is the shrinking argument of \cite[\S14.2]{feng} with an additional arbitrary common restriction.

For completeness use the determinant bound of \cite[\S4.3]{feng}. If $B=X'+G'$ on this submatrix satisfies $\|I_N-B\|_F\le\epsilon\sqrt N$ for $\epsilon=\sqrt{1-\eta/2}$, put $z=\operatorname{rank}B$ and $R=\operatorname{rank}X'$. The kernel costs $N-z$ squared error, so $z\ge(1-\epsilon^2)N$. For the orthogonal row-space projection $P$,
$\|P-B\|_F^2\le\epsilon^2N-(N-z)\le\epsilon^2z$.
Consequently $\|B\|_F\le(1+\epsilon)\sqrt z$. Any nonzero size-$z$ minor has absolute value at most $(1+\epsilon)^z$ by the arithmetic-geometric mean inequality on its squared singular values. Expanding the determinant by rows, at most $R$ rows can come from $X'$. Every term is a multiple of $2^{qz-(q+b)R}$ by the two grids. The nonzero determinant has absolute value at least that quantity. We conclude
\[
m+v k^2\ \ge\ R\ \ge\
(1-\epsilon^2)N\frac{q-\log_2(1+\epsilon)}{q+b}
\ \ge\ c_{\eta,C}\frac{k d}{1+b/q},
\]
since $q\ge1$ and $\epsilon<1$. In particular $k=1$ proves the matching common-width exponent. When $m\ge v$ the choice $k=\lceil\sqrt{m/v}\rceil$ gives $\sqrt{mv}\ge c'_{\eta,C}d/(1+b/q)$ if $m/v\le d^2$. Otherwise that inequality already follows from $v\ge1$. The roles of the banks are asymmetric because interchanging query and candidate coordinates changes which rows are tested. This completes the proof of Theorem~\ref{thm:diffuse}. \hfill$\square$

\subsection{Loss under the uniform distribution}

The nearly uniform law ignores the small set of nonedges. At zero fractional bits the uniform-law loss of the induced-matching construction can actually grow without bound. Every pair of edges in a common class contributes one distinct unit score. The scores on the desired diagonal account for $|E|$ of them. Thus the total number of false positives is $\sum_c |M_c|^2-|E|\ge |E|^2/V-|E|$, giving uniform mean squared loss at least $d^{1-o(1)}$ here. Total variation controls expectations of uniformly bounded observables. The squared error of an entire row can grow with $d$.

\subsection{Polynomial rates of convergence to uniformity}
For each fixed $\epsilon>0$ the same construction can attain $v\le d^{1+\epsilon}$ and $d^2\max\pi\le1+O(d^{-\delta})$ for some $\delta>0$. Take a sufficiently large \emph{constant} $a$ so that $\log(3c)/a<\epsilon$ in the color count. For a coordinate contribution $Z\in[0,h^2]$ to squared distance and an independent copy $Z'$, Jensen's inequality gives
\[
 \mathbb E\exp(t(Z-\mathbb EZ))\le\mathbb E\cosh(t(Z-Z'))\le\exp(t^2h^4/2).
\]
Independence and exponential Markov at $t=\pm h^{-4}$ give a missing fraction at most $2\exp(-r/(2h^4))$. This proves the claim with $\delta=1/(2ah^4\ln2)$.

Conversely put $D=\|\pi-\mathrm{Unif}\|_{\mathrm{TV}}$. If $D\le d^{-\delta+o(1)}$ with $\delta>0$, $1+b/q=d^{o(1)}$, and
\[
 \max(\rho,2-\delta)^2+\tau^2<4 ,
\]
the optimal loss tends to one by \cite[Corollary 14.4]{feng}. Indeed if $L_\pi\le1-\eta$, at most $2Dd^2/\eta$ rows have $d^2\pi_{ij}<1-\eta/2$. Replace their raw scores by the target and set the corresponding correction to zero. Each replacement uses a single first-bank term, the indicator of that query times its row of $Y-X$. The grid survives. The resulting uniform loss is at most $(1-\eta)/(1-\eta/2)$, contradicting the uniform theorem at the enlarged widths. These two estimates leave room between the sufficient rates.

\section{Fractional precision under uniform queries}\label{sec:bits}
Return to uniform queries. Fix $m=v=\lfloor d^{6/5}\rfloor$ and $q=2$. Let $\gamma_*$ be the infimum of exponents in $1+b/q=d^{\gamma+o(1)}$ allowing relative error $E_n\le1-\eta$ for some fixed $\eta>0$ eventually. Feng gives a lower bound of $\sqrt2-7/5$ and a one-bank upper bound of $4/5$ \cite[Corollary 14.4, \S15.3 and p.~133]{feng}. The next construction uses the binary positions for the \emph{internal labels of an integral factorization}. It needs no prior bound on the height of its coefficients.

\begin{theorem}\label{thm:pack}
Under the cited integral crossing result and Feng's lower bound,
\[
  \sqrt2-7/5\ \le\ \gamma_*\ \le\ \sqrt2-6/5 .
\]
The upper bound achieves vanishing error. It is sharp if at least one completed bank has rational entries whose reduced denominators contain at most $b$ factors of two.
\end{theorem}

\subsection{Packing integer products}
\begin{packing}
Consider an integer target $Y$ on any finite domain. Suppose modulo $2^q$ it is the sum of $s$ banks, each bank $j$ using $R_j$ products of integer functions of the two groups of a prescribed bipartition of the inputs. The bipartition can differ between banks. The integral factors may instead be specified over $\mathbb Z/2^q\mathbb Z$. Let $m_j\ge1$ be the desired widths and set
\[
R=\sum_jR_j,\qquad L=\max\big(1,\max_j\lceil R_j/m_j\rceil\big).
\]
For every integer $t\ge q$ there exists a score with these width bounds and grid precision $b=t(L-1)$ whose decoded entrywise maximum error is at most
\[
\frac{R(2^q-1)^2}{2^t-1}. \tag{P}
\]

\end{packing}
\begin{proof}
Replace every coefficient by its least nonnegative residue modulo $2^q$. This preserves the congruence, since the banks contain only products and sums. Partition each bank's product list into groups of size at most $L$, using at most $m_j$ groups. In one group write $u_h,v_h$ for its factors, $0\le h<\ell\le L$. Replace the entire group by
\[
\left(\sum_{h=0}^{\ell-1}2^{th}u_h\right)
\left(\sum_{k=0}^{\ell-1}2^{-tk}v_k\right).
\]
It is a single product with exactly the original input split. The diagonal $h=k$ returns the required products. When $h>k$, every new term is divisible by $2^q$. The sum of all diagonal terms over all groups is congruent to $Y$. Remove its surplus and every positive-shift term by the allowed correction. For each $h$, the negative-shift terms have absolute sum at most $(2^q-1)^2\sum_{r\ge1}2^{-tr}$, proving (P) after summation. No output has more than $t(L-1)$ fractional bits.
\end{proof}

In particular, for a nonzero integer target with $N$ entries and relative tolerance $0<\epsilon<1$ one can take
\[
t=\max\left(q,\ \left\lceil\log_2\!\left(1+\frac{R(2^q-1)^2\sqrt N}{\epsilon\|Y\|_F}\right)\right\rceil\right).
\]
For a binary target, ordinary reduction to the interval $[0,2^q)$ suffices whenever (P) is strictly below one. Indeed every surviving negative-shift term is nonnegative, so the decoded entries lie between the target and the target plus one, with the upper endpoint excluded. They already belong to this interval.

\begin{proof}[Proof of the upper bound in Theorem~\ref{thm:pack}]
The integral construction of \cite[Theorem 4.1]{geo} with equal unit rates and zero shift supplies two banks with at most $d^{\sqrt2+o(1)}$ terms each. If the construction uses slightly different alphabet sizes at index $N$, take the first $N$ for which both are at least $2^n$, then restrict. The two log sizes are $N+o(N)$, so $N/n\to1$. Pad with zero terms to the indicated rate. Use the lemma with $N$ in its entry-count notation equal to $d^4$ and $\epsilon=1/d$. The required $t$ is $O(q+n)$. Since $L=d^{\sqrt2-6/5+o(1)}$, we obtain the claimed exponent.
\end{proof}

\subsection{A converse under a denominator bound}
Denote the two completed banks by $P,Q$ and the final score by $X=P+Q$. Each bank has real matrix rank at most its width in its own prescribed flattening. The final score lies in $2^{-b}\mathbb Z$. For rational entries define the binary denominator length to be the exponent of two in the reduced denominator. Odd factors of the denominator can be arbitrarily large.

\begin{claim}
Suppose the entries of the two completed banks are rational with binary denominator lengths at most $B\ge b$. No restriction on the individual factors is needed. Let $q\ge1$ be the correction bit count, possibly varying with $n$. If the two width exponents are at most $\rho,\tau$ and
\[
\limsup_n n^{-1}\log_2(1+B/q)\le\gamma,\qquad
(\rho+\gamma)^2+(\tau+\gamma)^2<4,
\]
then the optimal relative error tends to one.
\end{claim}
It suffices to impose the denominator condition on \emph{one} bank, since the other equals its difference from the final score. For this precision model, with $B=b$, $m=v=\lfloor d^{6/5}\rfloor$ and $q=2$, the infimum precision exponent for a lasting gain equals $\sqrt2-6/5$. Indeed the packing upper bound has this exponent and each completed bank in that construction is itself dyadic with at most $b$ fractional bits.

The original question in \cite[p.~133]{feng} imposes a grid only on $X$. Its real summands may cancel arbitrary fractional parts. This result forces any improvement over packing to use decompositions for which even one rational bank of controlled binary denominator is impossible at the allowed widths. In particular, it rules out improvements from adjusting carries within separately stored binary tables.

\begin{proof}[Proof of the claim]

Let $D$ be the least common multiple of all odd parts of the denominators. Multiply both banks by an integer multiple of $D$ congruent to $1$ modulo $2^{B+q}$. The scaled sum differs from $X$ by a multiple of $2^q$ entrywise, so changing the allowed correction preserves the decoded table. Neither rank increases. After scaling both banks lie in $2^{-B}\mathbb Z$.

For a bank of rank $r>0$, its flattening multiplied by $2^B$ has an integer rank factorization $UV$ through $r$ coordinates. Indeed the subgroup spanned by its integer columns has an integral basis of size $r$. To see this, project onto any nonzero coordinate, choose a column combination giving the least positive generator of its image, then recurse on the subgroup with that coordinate zero. Each step removes one rational dimension. Rational rank equals real rank for integer matrices. Rank-zero banks require no action.

Reduce both factors entrywise modulo $2^{B+q}$, preserving the divided product modulo $2^q$. Set $R=2^q$ and $L=\lceil (B+q)/q\rceil$. Expand
\[
U=\sum_{i=0}^{L-1} R^i U_i,\qquad V=\sum_{j=0}^{L-1} R^j V_j
\]
with digits in $[0,R-1]$. Use the same cutoff for both banks, with $r_*$ the larger of the width caps. Set
\[
h=\left\lceil\log_2(r_* L^2 d^2)\right\rceil,\qquad
k=\max\{0,\lfloor (B-h)/q\rfloor-1\}.
\]
The compressed-precision bank is
\[
2^{-B}\sum_{i=0}^{L-1} R^i U_i\left(\sum_{j:\ j+i\ge k}R^j V_j\right).
\]
Its rank is at most $rL$. Its precision is $B'=B-kq$, which lies between zero and $h+2q$. When $k>0$ the absolute entrywise error caused by dropping terms is at most
\[
2^{-B} r L^2 R^{k+1}\le 2^{-h}r L^2\le d^{-2}.
\]
For $k=0$ the error is zero. Each removed term was bounded using $R^{i+j}\le R^{k-1}$ and the two digits each smaller than $R$.

Across $d^4$ entries and two banks the total new relative Frobenius error is at most $2/d$, since the target has norm $d$. The conversion is uniform over score sizes and corrections. Now $L\le2+B/q$ and $h=O(n)$ under the hypotheses of the claim. Thus $B'/q=O(n+1)$. Apply \cite[Corollary 14.4]{feng} to the resulting final grid, where the widths have exponents at most $\rho+\gamma,\tau+\gamma$ and the log precision ratio divided by $n$ vanishes.
\end{proof}

\section{An exact decay exponent at sublinear precision}\label{sec:sharp}

For uniform queries let $E_n$ be the infimum relative Frobenius error. Suppose $b=o(n)$, where $d=2^n$, and let $q\ge1$ be arbitrary. This includes fixed precision. The next theorem measures the saving over the zero score. It is conditional on the flat rectangular strong converse in our companion paper \cite{weighted}.

\begin{theorem}\label{thm:gain}
If $\log m=n\rho+o(n)$ and $\log v=n\tau+o(n)$, then
\[
 1-E_n=d^{-(2-\sqrt{\rho^2+\tau^2})_++o(1)} .
\]
\end{theorem}

\begin{proof}
Put $w=\sqrt{\rho^2+\tau^2}$. For $0<z<\min(1,w/2)$ retain only $2^{\lfloor nz\rfloor}$ labels on each wire. The integral crossing construction \cite[Theorem 4.1]{geo} supplies exact scores on this smaller square with zero extension elsewhere. Indeed one can decrease both positive rates slightly while staying above the circle for the reduced alphabets, then apply the flat rectangle proposition in \cite{weighted}. If one rate vanishes the other can enumerate the matches. Thus $1-E_n^2\ge d^{2z-2+o(1)}$. With $w=0$ keep a single match. Now use $1-E_n\ge (1-E_n^2)/2$ and take the limit in $z$.

For the converse suppose $w<2$ and along a subsequence some decoded table has error at most $1-\delta$ with $\delta d^2\ge d^{w+\eta}$ for fixed $\eta>0$. Reduce the raw score modulo two, choosing representatives in $[-1,1]$ and resolving ties at the matched positions in favor of $+1$. Call the resulting array $T$. Keep the centered $T$ throughout the construction. Measure error using distance to even integers on unmatched positions and to odd integers on matches. This can only improve the original error, since $2^q\mathbb Z\subseteq2\mathbb Z$.

Let $N$ be the number of nonzero centered entries at matched addresses $(i,j,i,j)$. The other $d^2-N$ matches each cost one. Hence $N\ge\delta d^2$, and the sum of squares of all unmatched entries is at most $N$. Among the $b+1$ dyadic classes of nonzero matched magnitudes choose one with at least $N/(b+1)$ entries. Some integer $M=2^a$ with $0\le a\le b$ puts their magnitudes in $(1/2,1]$.

\paragraph{Grouping the good addresses.}
View these entries as edges on the two label alphabets. By sorting the positive row degrees into $(R/2,R]$ for powers of two $R$, retain a set of rows carrying
$N'\ge N/((b+1)(n+1))$ class edges with degrees in a single bin. Restrict both ends of the first wire to those rows. The maximum column degree is now at most $2N'/R$. Hash row labels and column labels independently and uniformly into
\[
 g=\lceil 16N'/R\rceil,\qquad h=\lceil16R\rceil
\]
buckets. Thus $gh=\Theta(N')$. For distinct edges the expected number of ordered colliding pairs is at most
\[
 N' R/h+N'(2N'/R)/g+(N')^2/(gh)<N'/2 .
\]
The three terms count pairs sharing a row, sharing a column, or sharing neither. Some choice occupies at least $N'/2$ bucket pairs. Fix it. The two ends of each wire use the same map, summing over the fibers on each of the four legs separately.

\paragraph{Keeping a visible match.}
Before summation multiply by $M$, and by independent fair signs on all four legs, using separate signs even at matched ends. On the first two legs also multiply by independent fair zero-one selectors $r_i,s_j$. Temporarily consider only the matched part of $T$. In each occupied bucket pair pick one class edge $(i,j)$. Condition on all signs and all selectors except $r_i,s_j$. The mixed difference of the four possible aggregated values, as these selectors vary, is exactly $\pm M T_{ijij}$. Its distance to $2\mathbb Z$ exceeds $1/2$. The triangle inequality modulo two gives at least one of the four values distance at least $1/8$ from $2\mathbb Z$. Such a value has distance at most $7/8$ to $1+2\mathbb Z$. Every other matched position has distance at most one to this coset. Thus for the matched part alone, the expected squared modular error is at most $(1-c)gh$ for an absolute $c>0$. There is no contribution at unmatched output addresses from this part.

\paragraph{Controlling the other entries.}
Additionally, before summing, apply $p$ independent masks
\[
 \tfrac12(1+\alpha_i\alpha_k\beta_j\beta_l)
\]
with independent fair signs on the two alphabets, refreshed at each step. All matches survive. Every other entry survives with probability $2^{-p}$. Each mask is integer valued and a sum of two products of local functions, so it preserves both grids and at most doubles the two widths. The other operations are integer leg maps. Apply every operation to the raw score and the correction separately.

Conditional on masks and selectors, the four independent families of signs used for the visible match make products for \emph{distinct input quadruples} orthogonal in expectation, including when only one pair agrees. Consequently the expected squared norm from all unmatched inputs after summation is at most $M^2 2^{-p}N$. Choose
\[
 p=2b+\lceil\log((b+1)(n+1))\rceil+C_0
\]
with $C_0$ a sufficiently large absolute integer. This is $o(n)$ and the last bound is at most $c^2gh/16$. By the triangle inequality for distance to the target modulo two and the $L^2$ triangle inequality over the randomness, some output has relative error at most $\sqrt{1-c}+c/4<1$ after choosing a new entrywise correction.

Passing to a subsequence, let $x,y$ be the limits of $\log g/n,\log h/n$. Then $x+y\ge w+\eta$, so $\max(\rho,\tau)<x+y$ and $\rho^2+\tau^2<2(x^2+y^2)$. Both widths have grown by only $2^{o(n)}$. The new bit counts are $b,1$. The flat rectangular converse in \cite{weighted} forces error tending to one, a contradiction.
\end{proof}

The proof uses sublinear $b$ to pay for the masks. It does not establish this exponent for arbitrary linear fractional precision.

\disclosure

\end{document}